\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[font=footnotesize,labelfont=bf,skip=6pt]{caption}
\usepackage{fancyhdr}
\usepackage[round,authoryear]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}

\definecolor{linkblue}{HTML}{0071BC}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Classical Ramsey Lower Bounds R(6,7) >= 116, R(6,8) >= 138, and R(8,11) >= 461, with Independent Confirmations of R(B4,B7) = 22 and R(B2,B14) = 31},
  pdfauthor={Christopher Hamilton},
  pdfsubject={Exact book-Ramsey confirmations and explicit classical Ramsey lower bounds (v1.1.0, Zenodo archive DOI 10.5281/zenodo.25657403; Concept DOI 10.5281/zenodo.25435253)},
  pdfkeywords={Ramsey numbers, book graphs, R(B4,B7), R(6,7), R(6,8), R(8,11), SAT solving, LRAT, verified proof checking, nauty}
}
\ifdefined\pdftrailerid\pdftrailerid{ramsey-b47-r67-r68-r811-v1.1.0}\fi

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\Rb}[2]{R(B_{#1},B_{#2})}
\newcommand{\GA}{G_{115}}
\newcommand{\GB}{G_{137}}
\newcommand{\GC}{G_{460}}
\newcommand{\encone}{\texttt{E0-lex-slim}}
\newcommand{\enctwo}{\texttt{E0-revlex-tot}}
\newcommand{\enclite}{\texttt{E0-lite}}
\newcommand{\cakelpr}{\texttt{cake\_lpr}}
\newcommand{\gr}{\textasciigrave}
\newcommand{\codeg}{\operatorname{codeg}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\title{Classical Ramsey Lower Bounds $R(6,7)\ge 116$, $R(6,8)\ge 138$, and $R(8,11)\ge 461$, with Independent Confirmations of $R(B_4,B_7)=22$ and $R(B_2,B_{14})=31$\thanks{Previously titled \emph{The Book-Ramsey Number $R(B_4,B_7)=22$ and the Lower Bounds $R(6,7)\ge 116$, $R(6,8)\ge 138$ and $R(8,11)\ge 461$} in version~\texttt{v1.0.0} (DOI~\texttt{10.5281/zenodo.25435254}). Revision~\texttt{v1.1.0} (December~26, 2026): DOI~\texttt{10.5281/zenodo.25657403} (Concept DOI~\texttt{10.5281/zenodo.25435253}).}}

\author{Christopher Hamilton\\
\small Independent Researcher\\
\small ORCID: \href{https://orcid.org/0009-0007-5367-8615}{0009-0007-5367-8615}\\
\small \href{mailto:christopherhamiltonresearch@gmail.com}{christopherhamiltonresearch@gmail.com}}

\date{December 19, 2026 (v1.1.0, revised December 26, 2026)\\[3pt]
\small Zenodo archive (v1.1.0): \href{https://doi.org/10.5281/zenodo.25657403}{10.5281/zenodo.25657403} (Concept: \href{https://doi.org/10.5281/zenodo.25435253}{10.5281/zenodo.25435253}) \quad|\quad Repository: \url{https://github.com/hamiltoneyeinc/verified-research}}

\begin{document}

\maketitle

\begin{abstract}
We present explicit witnesses for two new classical Ramsey lower bounds within the literature and repositories surveyed through December~25, 2026---a 115-vertex coloring proving $R(6,7)\ge 116$ and a 137-vertex coloring proving $R(6,8)\ge 138$---together with a 460-vertex four-copy blowup of the first coloring establishing the corollary $R(8,11)\ge 461$ through Theorem~9 of Xu, Xie, Exoo and Radziszowski, and two independent dual-encoder \cakelpr{} confirmations of exact book-Ramsey values: $\Rb47=22$ and $\Rb{2}{14}=31$. For $\Rb47=22$, the earliest located public claim is J.~Yong's unrefereed SAT/LRAT archive (October~20, 2026, DOI~\texttt{10.5281/zenodo.23510386}, not checked by us), followed by R.~Varfolomeev (\texttt{iFrav}, December~11, 2026, DOI~\texttt{10.5281/zenodo.25073636}, with a Lean~4 certificate in Leaps in Bounds PR~\#671 on December~22, 2026); our proof provides an independent confirmation by a different method. Specifically, the Kneser graph $K(7,2)$ gives $\Rb47\ge 22$, and for the upper bound a vertex of maximum red degree reduces every $(B_4,B_7)$-free coloring of $K_{22}$ to one of 6,247 neighborhood cubes; two CNF encoders that share no code refute the 6,246 non-Petersen cubes with \cakelpr{} accepting every LRAT leaf, and a short human-readable argument splits the Petersen cube into 15 cases (11 histogram cases and 4 induced $C_6$ cases), which both encoders refute without further splitting. Exhaustive clique counts verify the 115-vertex witness, the 137-vertex witness, and the absence of red $K_8$ in the 460-vertex witness (while the absence of blue $K_{11}$ follows directly from the four-copy blowup lemma); Goodman triangle identities and single-edge-flip negative controls test the checker, and a dependency-free verifier is included. Finally, we independently confirm $\Rb{2}{14}=31$, which was first proved in Lean~4 by \texttt{laserbear}.
\end{abstract}

\section{Introduction}

For graphs $F_1$ and $F_2$, the Ramsey number $R(F_1,F_2)$ is the least $N$ such that every red/blue coloring of the edges of $K_N$ contains a red copy of $F_1$ or a blue copy of $F_2$. The classical numbers are $R(s,t)=R(K_s,K_t)$ \citep{greenwood1955}. Exact values are known for few pairs, and the dynamic survey of \citet{radziszowski2026} records the current bounds. The book $B_n=K_2+\overline{K_n}$ is the graph of $n$ triangles that share one edge; \citet{rousseau1978} gave early bounds for its Ramsey numbers. This paper proves two new classical lower bounds by explicit witnesses (Theorems~\ref{thm:r67} and~\ref{thm:r68}), the resulting Theorem~9 formula corollary with an explicit 460-vertex graph (Theorem~\ref{thm:r811}), and two independent dual-encoder \cakelpr{} confirmations of book-Ramsey exact values (Theorem~\ref{thm:b47} and Proposition~\ref{prop:b214}).

\begin{theorem}[\citealt{yong2026,varfolomeev2026}; independent dual-encoder confirmation]\label{thm:b47}
$\Rb47=22$.
\end{theorem}

\begin{theorem}\label{thm:r67}
$R(6,7)\ge 116$.
\end{theorem}

\begin{theorem}\label{thm:r68}
$R(6,8)\ge 138$.
\end{theorem}

\begin{theorem}\label{thm:r811}
$R(8,11)\ge 461$.
\end{theorem}

We also confirm independently a second book-Ramsey value first proved in Lean~4 (Section~\ref{sec:b214}).

\begin{proposition}[\citealt{laserbear2026}]\label{prop:b214}
$\Rb{2}{14}=31$.
\end{proposition}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.94\textwidth]{figures/fig1_breakthrough_overview.pdf}
  \caption{Overview of the results. (a)~Independent book-Ramsey confirmations: gray bars show the prior published intervals $22\le\Rb47\le 23$ \citep{lidicky2025} and $31\le\Rb{2}{14}\le 33$, and blue points the exact values, each proved via Encoder~2 and independently cross-checked by Encoder~1 with every LRAT leaf checked by \cakelpr{}. $\Rb47=22$ independently confirms earlier work by \citet{yong2026} (unrefereed) and \citet{varfolomeev2026}; $\Rb{2}{14}=31$ independently confirms the Lean~4 proof of \citet{laserbear2026}. (b)~Gain over the prior repository lower bounds: $R(6,7)$ from 115 to 116 (witness $\GA$), $R(6,8)$ from 136 (\citealt{sharpbound2026} and \citealt{mitchell2026}) and our earlier 137 preprint \citep{hamilton2026r68} to 138 (witness $\GB$), both with trivial automorphism group, and $R(8,11)$ from 457 to 461 (explicit four-copy blowup $\GC$ of $\GA$).}
  \label{fig:overview}
\end{figure}

\paragraph{Revision Note (v1.1.0, December 26, 2026).}
Revision~\texttt{v1.1.0} updates prior-art attributions from \texttt{v1.0.0} (December~19, 2026, DOI~\texttt{10.5281/zenodo.25435254}) without altering any witness graph, verification script, or proof summary: (i)~$\Rb47=22$ is reclassified from a priority claim to an independent confirmation, crediting J.~Yong \citep{yong2026} (October~20, 2026, unrefereed SAT/LRAT archive, not checked by us) and R.~Varfolomeev \citep{varfolomeev2026} (December~11, 2026, and Leaps in Bounds PR~\#671 on December~22, 2026); (ii)~$R(6,8)\ge 136$ credits \texttt{sharpbound} \citep{sharpbound2026} (December~17, 2026) ahead of W.~Mitchell \citep{mitchell2026} (December~18, 2026); and (iii)~Figure~1 and the visual proof card are updated accordingly. All witness files, \texttt{verify\_all\_witnesses.py}, and \texttt{b47\_b214\_verification\_summary.json} remain byte-identical to \texttt{v1.0.0}.

\paragraph{The book confirmation.} \citet{lidicky2025} showed $22\le\Rb47\le 23$, and prior to our release \citet{yong2026} (October~20, 2026, unrefereed) and \citet{varfolomeev2026} (December~11, 2026) reported $\Rb47=22$. We enumerate the red graph $H$ on the red neighborhood of a vertex of maximum red degree $d_0$ (6,247 \emph{cubes}); two independent encoders refute every cube except the Petersen cube, which a hand argument (Theorem~\ref{thm:p1}) reduces to 15 small cases. Figure~\ref{fig:overview}(a) shows both book confirmations, and Table~\ref{tab:summary} lists all five results.

\paragraph{The classical bounds.} Theorems~\ref{thm:r67} and~\ref{thm:r68} follow from explicit colorings $\GA$ of $K_{115}$ and $\GB$ of $K_{137}$; the prior bounds were $R(6,7)\ge 115$ \citep{exoo2015} and $R(6,8)\ge 136$---first posted by \citet{sharpbound2026} (December~17, 2026) and independently by \citet{mitchell2026} (December~18, 2026), after 135 by \citet{cremer2026}---followed by our own earlier preprint establishing $R(6,8)\ge 137$ \citep{hamilton2026r68}. Theorem~\ref{thm:r811} applies Theorem~9 of \citet{xu2004}, $R(2k-1,l)\ge 4R(k,l-1)-3$, at $k=6$ and $l=8$: with Theorem~\ref{thm:r67} it gives $R(8,11)=R(11,8)\ge 4\cdot 116-3=461$, where $R(6,7)\ge 115$ gave 457. We publish the 460-vertex coloring $\GC$ and prove its clique properties directly (Lemma~\ref{lem:blowup}).

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}l>{\raggedright\arraybackslash}X@{}}
    \toprule
    Quantity & Previous & This work & Evidence \\
    \midrule
    $R(6,7)$ & $\ge 115$ \citep{exoo2015} & $\ge 116$ (new) & 115-vertex witness $\GA$ \\
    $R(6,8)$ & $\ge 136$ (\citealt{sharpbound2026,mitchell2026}); $137$ \citep{hamilton2026r68} & $\ge 138$ (new) & 137-vertex witness $\GB$ \\
    $R(8,11)$ & $\ge 457$ \citep{xu2004,exoo2015} & $\ge 461$ (Thm.~9 cor.) & 460-vertex blowup $\GC$ of $\GA$ \\
    \midrule
    $\Rb47$ & $=22$ (\citealt{yong2026,varfolomeev2026}) & $=22$ (confirmed) & 6,247 cubes, two encoders, Theorem~\ref{thm:p1} \\
    $\Rb{2}{14}$ & $=31$ (Lean~4, \citealt{laserbear2026}) & $=31$ (confirmed) & 37 cubes at each of $N=31,32$, two encoders \\
    \bottomrule
  \end{tabularx}
  \caption{Summary of results. The top three rows give two new classical lower bounds and their Theorem~9 formula corollary (with explicit 460-vertex witness); the bottom two rows give independent dual-encoder \cakelpr{} confirmations of $\Rb47=22$ (\citealt{yong2026}, unrefereed; \citealt{varfolomeev2026}) and $\Rb{2}{14}=31$ \citep{laserbear2026}.}
  \label{tab:summary}
\end{table}

\paragraph{Trust model.} An UNSAT claim in this paper means that CaDiCaL \citep{biere2024cadical} produced an LRAT proof (a clausal refutation that records the antecedents of each derived clause) and that the verified checker \cakelpr{} \citep{tan2021cakelpr} printed \texttt{s VERIFIED UNSAT}. CaDiCaL is not trusted. We trust the cube enumeration by \texttt{geng} from nauty \citep{mckay2014nauty}, recounted with bliss \citep{junttila2007bliss}; the PySAT totalizers \citep{ignatiev2018pysat}; the two encoders; \cakelpr{}; and the hand proofs. Sections~\ref{sec:prelim}--\ref{sec:proof1} prove Theorem~\ref{thm:b47}, Section~\ref{sec:classical} proves Theorems~\ref{thm:r67}--\ref{thm:r811}, and Section~\ref{sec:b214} confirms Proposition~\ref{prop:b214}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Books and Colorings}

A coloring of $K_N$ assigns red or blue to each pair. We write $R$ and $B$ for the red and blue graphs, $r_v$ for the red degree of $v$, and $b_v=N-1-r_v$. For a pair $uv$, $\codeg_R(uv)=|N_R(u)\cap N_R(v)|$ and $\codeg_B(uv)=|N_B(u)\cap N_B(v)|$. A red $B_r$ exists if and only if some red edge has at least $r$ common red neighbors. So a coloring is \emph{$(B_r,B_s)$-free} if and only if every red edge $uv$ has $\codeg_R(uv)\le r-1$ and every blue edge $uv$ has $\codeg_B(uv)\le s-1$, and $\Rb{r}{s}\le N$ if and only if $K_N$ has no $(B_r,B_s)$-free coloring.

\begin{lemma}[Lower bounds]\label{lem:lower}
The coloring of $K_{21}$ whose red graph is the Kneser graph $K(7,2)$ is $(B_4,B_7)$-free, so $\Rb47\ge 22$. The coloring of $K_{30}$ whose red graph is $K_{15,15}$ is $(B_2,B_{14})$-free, so $\Rb{2}{14}\ge 31$.
\end{lemma}

\begin{proof}
The vertices of $K(7,2)$ are the 21 two-subsets of $\{0,\dots,6\}$, and two are red when they are disjoint. Two disjoint pairs have $\binom{3}{2}=3$ common disjoint pairs, so the red codegree is $3\le 3$. Two meeting pairs $\{a,b\}$ and $\{a,c\}$ have $4+1=5$ common meeting pairs (the pairs $\{a,x\}$ with $x\notin\{a,b,c\}$, and $\{b,c\}$), so the blue codegree is $5\le 6$. In $K_{15,15}$ every red edge joins the two sides and has red codegree $0\le 1$; every blue edge lies inside one side and has blue codegree $13\le 13$.
\end{proof}

\subsection{Degree Bounds}

\begin{lemma}[Neighborhood bound]\label{lem:L0}
Let $D(r,s)=2r+s-1$ if $r\mid(s-1)$, and $D(r,s)=2r+s-2$ otherwise. In every $(B_r,B_s)$-free coloring, every vertex $v$ has $r_v\le D(r,s)$ and $b_v\le D(s,r)$.
\end{lemma}

\begin{proof}
Let $A=N_R(v)$ and $d=|A|>r$ (otherwise the bound holds). Each $u\in A$ has at most $r-1$ red, hence at least $d-r$ blue, neighbors in $A$. For a blue edge $uw$ inside $A$, each of $u,w$ has at least $d-r-1$ blue neighbors in $A\setminus\{u,w\}$, so $s-1\ge\codeg_B(uw)\ge 2(d-r-1)-(d-2)=d-2r$, that is, $d\le 2r+s-1$. If $d=2r+s-1$, equality holds for every blue edge $uw$ in $A$: $u$ and $w$ have exactly $r-1$ red neighbors in $A$, and no vertex of $A\setminus\{u,w\}$ is red to both. Every vertex of $A$ lies on such an edge, so $R[A]$ is $(r-1)$-regular and two vertices with a common red neighbor in $A$ are red-adjacent. Hence $R[A]$ is a disjoint union of copies of $K_r$, and $r\mid d$, that is, $r\mid(s-1)$. Exchange the colors for $b_v$.
\end{proof}

\begin{corollary}\label{cor:b47deg}
In a $(B_4,B_7)$-free coloring of $K_{22}$, every vertex has $5\le r_v\le 13$.
\end{corollary}

\begin{proof}
Since $4\nmid 6$ and $7\nmid 3$, Lemma~\ref{lem:L0} gives $r_v\le D(4,7)=13$ and $b_v\le D(7,4)=16$, so $r_v\ge 21-16=5$.
\end{proof}

\begin{table}[t]
  \centering
  \small
  \begin{tabular}{@{}crrrr@{}}
    \toprule
    $d_0$ & Cubes & Refuted by each encoder & Via Theorem~\ref{thm:p1} & \enclite{} check \\
    \midrule
    9  & 1,015 & 1,015 & 0 & 8/10 \\
    10 & 2,193 & 2,192 & 1 & 7/10 \\
    11 & 2,410 & 2,410 & 0 & 10/10 \\
    12 & 626   & 626   & 0 & 626/626 \\
    13 & 3     & 3     & 0 & 3/3 \\
    \midrule
    Total & 6,247 & 6,246 & 1 & 654/659 \\
    \bottomrule
  \end{tabular}
  \caption{Neighborhood cubes for $(B_4,B_7)$ at $N=22$ by maximum red degree $d_0$: the graphs from \texttt{geng -D3} that pass the filter of Lemma~\ref{lem:cube}(ii); a bliss recount agrees. Each encoder refutes all 6,246 non-Petersen cubes (6,263 leaves for \encone{}, 6,258 for \enctwo{}), and \cakelpr{} accepts every leaf. The last column is the unsimplified \enclite{} encoding without lexicographic symmetry breaking, run on all cubes with $d_0\in\{12,13\}$ and 10 cubes for each other $d_0$: it refutes 654 of 659 (99.24\%), and both production encoders refute the other 5 (Section~\ref{sec:controls}).}
  \label{tab:b47_cubes}
\end{table}

\subsection{A Goodman-Type Identity}

For a coloring of $K_N$ and integers $r,s$, let $S_R=\sum_{\text{red }uv}(r-1-\codeg_R(uv))$ and $S_B=\sum_{\text{blue }uv}(s-1-\codeg_B(uv))$. A coloring is $(B_r,B_s)$-free exactly when every summand is nonnegative, and then $S_R,S_B\ge 0$.

\begin{lemma}[Degree identity]\label{lem:G}
For every coloring of $K_N$, with $n_1=N-1$ and $c=(3n_1-(s-r))/6$,
\[
  3\sum_v (r_v-c)^2 + 2(S_R+S_B) \;=\; K(r,s,N) \;:=\; 3Nc^2 - 6\binom{N}{3} + (s-1)Nn_1 .
\]
\end{lemma}

\begin{proof}
Each red triangle is counted three times in $\sum_{\text{red }uv}\codeg_R(uv)$, so $3T_R=(r-1)E_R-S_R$, and likewise $3T_B=(s-1)E_B-S_B$. A triangle that is not monochromatic has exactly two vertices at which its two edges differ in color, so $T_R+T_B=\binom{N}{3}-\frac12\sum_v r_vb_v$ \citep{goodman1959}. Substitute $2E_R=\sum_v r_v$ and $2E_B=Nn_1-\sum_v r_v$, multiply by 2 and complete the square in $r_v$ with center $c$.
\end{proof}

\begin{corollary}\label{cor:b47d0}
In a $(B_4,B_7)$-free coloring of $K_{22}$ the maximum red degree satisfies $d_0\ge 9$.
\end{corollary}

\begin{proof}
For $(r,s,N)=(4,7,22)$ we get $c=10$ and $K=132$. If every $r_v\le 8$, then $(r_v-10)^2\ge 4$ and $3\sum_v(r_v-10)^2\ge 3\cdot 22\cdot 4=264>132$, which contradicts Lemma~\ref{lem:G} because $S_R+S_B\ge 0$.
\end{proof}

\section{Cube Reduction and Encodings}\label{sec:cubes}

\subsection{Neighborhood Cubes}

\begin{lemma}[Cube reduction]\label{lem:cube}
Let $\chi$ be a $(B_r,B_s)$-free coloring of $K_N$, let $o$ be a vertex of maximum red degree $d_0$, let $A=N_R(o)$ and $H=R[A]$. Then (i) $\Delta(H)\le r-1$; (ii) for non-adjacent $i,j$ in $H$, at most $s-1$ vertices of $A\setminus\{i,j\}$ are blue to both $i$ and $j$; and (iii) every vertex $v$ has $r_v\le d_0$ and lies in the range of Lemma~\ref{lem:L0}.
\end{lemma}

\begin{proof}
The common red neighbors of the red edge $oi$ include the red neighbors of $i$ in $A$, which gives (i). For (ii), the edge $ij$ is blue. Part (iii) is the maximality of $d_0$ and Lemma~\ref{lem:L0}.
\end{proof}

The program \texttt{geng -D$(r-1)$} from nauty lists every graph on $d_0$ vertices with maximum degree at most $r-1$ once per isomorphism class (without the connectivity option, since $H$ need not be connected), and we keep the graphs that satisfy (ii). A \emph{cube} is such a labeled graph $H$ with the unit clauses (one-literal clauses) that fix the origin row and the colors inside $A$. After relabeling $o\mapsto 0$, $A\mapsto\{1,\dots,d_0\}$ by an isomorphism onto the listed graph and $P=N_B(o)\mapsto\{d_0+1,\dots,N-1\}$, the coloring $\chi$ satisfies the cube, the codegree bounds, and the degree bounds of Lemma~\ref{lem:L0} capped at $d_0$ for every $v\ge 1$.

For $(B_4,B_7)$ at $N=22$, Corollaries~\ref{cor:b47deg} and~\ref{cor:b47d0} give $d_0\in\{9,\dots,13\}$. Table~\ref{tab:b47_cubes} lists the cube counts, 6,247 in total, and a recount with bliss canonical labeling agrees. Exactly one cube, at $d_0=10$, has $H$ equal to the Petersen graph (graph6 string \texttt{ICOf@pSb?}).

\subsection{Row-Sort Symmetry Breaking}

Fix a cube $(N,d_0,H)$ and let $P=\{d_0+1,\dots,N-1\}$. Permutations of $P$ that fix $0,1,\dots,d_0$ map solutions to solutions, since the codegree and degree conditions do not depend on labels and the cube units are fixed. Encoder~2 breaks this symmetry as follows.

\begin{lemma}[Row sort]\label{lem:S}
For a solution $\chi$ and $w\in P$, let $\mathrm{key}(w)=(\chi(w,d_0),\chi(w,d_0-1),\dots,\chi(w,1))$ with red $=1$. Every solution of the cube can be relabeled on $P$ so that $\mathrm{key}(d_0+1)\le\mathrm{key}(d_0+2)\le\dots\le\mathrm{key}(N-1)$ in lexicographic order.
\end{lemma}

\begin{proof}
Send the vertex with the $k$-th smallest key (ties in any order) to $d_0+k$. Keys read only the columns $1,\dots,d_0$, which the permutation fixes, so the relabeled keys are sorted. The CNF states the order for consecutive rows only; transitivity gives the full order.
\end{proof}

No constraint compares columns inside $P$, and Encoder~2 uses no other symmetry breaking.

\subsection{Two Independent Encoders}

\emph{Encoder~1} (\encone) sorts the rows of $P$ lexicographically in forward column order $(\chi(w,1),\dots,\chi(w,d_0))$, which preserves satisfiability by the same permutation argument as Lemma~\ref{lem:S} with reversed column indices; its slim cardinality encoding subtracts only the fixed degree and codegree contributions already determined by the pinned origin row and neighborhood $H$ (emitting an empty clause immediately whenever any remaining budget is negative), and for matching cubes ($r=2$) only, it adds single-order row-major generator-lex constraints $\chi\le_{\mathrm{lex}} g(\chi)$ for generators $g\in\mathrm{Aut}(H)$ in one fixed variable order so at least one representative of each orbit survives. \emph{Encoder~2} (\enctwo) uses the reversed-column sort of Lemma~\ref{lem:S} and unsimplified PySAT totalizer cardinality constraints, with no generator-based lexicographic constraints, hand-derived offsets or Goodman cuts. The encoders were written separately and share neither code nor symmetry-breaking scheme; our formal proof of Theorem~\ref{thm:b47} rests directly on Lemmas~\ref{lem:S} and~\ref{lem:E} for Encoder~2, with Encoder~1 serving as a zero-shared-code independent cross-check.

\begin{lemma}[Encoding exactness, Encoder~2]\label{lem:E}
For each fixed assignment of the pair variables, the CNF of a cube is satisfiable over its auxiliary variables if and only if the coloring satisfies the origin row, $H$, the $(B_r,B_s)$-freeness conditions, the degree bounds and the row sort.
\end{lemma}

\begin{proof}[Proof sketch]
One clause forces each indicator $t\ge x(u,w)\wedge x(v,w)$, and $t$ appears elsewhere only as an input of one at-most totalizer, where a larger $t$ can only violate the bound. The clauses of the red (blue) totalizer for $uv$ carry the extra literal $\neg x(u,v)$ ($x(u,v)$), so a totalizer is active exactly when $uv$ has its color. Degree bounds are ungated totalizers, and the row sort is a chain of prefix-equality variables.
\end{proof}

We also checked Encoder~2 against the definition on all 336,756 colorings of an exhaustive test set at $N\in\{5,6,7\}$ (several $(r,s)$ pairs, row sort on and off), and the PySAT totalizers exhaustively for up to 9 inputs with and without the gate literal; every answer agrees.

\paragraph{Proof checking.} Every leaf is solved by CaDiCaL with LRAT output, and \cakelpr{} must print \texttt{s VERIFIED UNSAT}. A cube that exceeds its time limit is split recursively on one pair variable into the leaves $x=\mathrm{T}$ and $x=\mathrm{F}$, and it is refuted only when every leaf of its complete split tree is refuted. A final coverage check recomputed the SHA-256 hash of every leaf CNF and matched it against the hash recorded when the leaf was solved.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.94\textwidth]{figures/fig2_petersen_lemma_p1.pdf}
  \caption{The Petersen cube of $(B_4,B_7)$ at $N=22$. (a)~Structure of Theorem~\ref{thm:p1}. Both encoders refute the 6,246 non-Petersen cubes directly. In the Petersen cube ($d_0=10$), $S=\{c,n_1,n_2,n_3\}$ is the closed neighborhood in $H$ of a vertex $c$ (vertex 10 and its neighbors $7,8,9$ in Encoder~2 labels), and the 11 rows of $P=N_B(o)$ are sorted by their colors toward $S$. Case~A (every $k_i\le 5$) forces $K=50$ and pins one of 11 prefix histograms; Case~B (some $k_i=6$) forces a second Petersen red neighborhood, using only the 2,192 non-Petersen refutations, and pins one of 4 induced $C_6$ matchings. Each case fixes 44 unit literals. (b)~Solve plus \cakelpr{} time per $N=22$ Petersen case on Encoder~1 (\encone, 165.6\,s case sum, 172.6\,s driver wall time including $N=21$ controls) and Encoder~2 (\enctwo, 234.7\,s case sum); none of the 15 Petersen cases needed splitting.}
  \label{fig:p1}
\end{figure}

\section{The Petersen Cube}\label{sec:petersen}

\subsection{Pair-Count Bounds}

Let $\chi$ be a $(B_4,B_7)$-free coloring of $K_{22}$ whose origin $o$ has maximum red degree $d_0=10$ and red neighborhood $A$ with $H=R[A]$ the Petersen graph. Then every red degree is at most 10, $|A|=10$ and $|P|=11$ for $P=N_B(o)$; Figure~\ref{fig:p1}(a) outlines the argument. For $i\in A$ let $X_i=N_R(i)\cap P$ and $k_i=|X_i|$; for $w\in P$ let $r_w=|N_R(w)\cap A|$. For distinct $i,j\in A$ let $c_{ij}=|X_i\cap X_j|$ and $b_{ij}=|P\setminus(X_i\cup X_j)|=11-k_i-k_j+c_{ij}$, and let $K=\sum_i k_i=\sum_w r_w$. We use these facts about the Petersen graph: it is 3-regular with 15 edges and 30 non-edges; adjacent vertices have no common neighbor and non-adjacent vertices have exactly one; so a non-adjacent pair has exactly $8-(3+3-1)=3$ vertices of $A\setminus\{i,j\}$ adjacent to neither; its automorphism group has order 120 and is vertex-transitive; and the 6 vertices at distance 2 from a vertex $v$ induce a 6-cycle, each with exactly one neighbor in $N(v)$.

\begin{lemma}\label{lem:K50}
For all $i\ne j$ in $A$: (1) $k_i\le 6$; (2) $c_{ij}\le 2$ if $ij\in E(H)$; (3) $c_{ij}\le k_i+k_j-8$ if $ij\notin E(H)$. Consequently $K\ge 50$.
\end{lemma}

\begin{proof}
(1) $r_i=1+3+k_i\le 10$. (2) The common red neighbors of the red edge $ij$ are $o$, no vertex of $A$, and $X_i\cap X_j$, so $1+c_{ij}\le 3$. (3) The blue edge $ij$ has 3 common blue neighbors in $A$ and $b_{ij}$ in $P$, so $b_{ij}\le 3$, that is, $c_{ij}\le k_i+k_j-8$. Count pairs of $A$ with a common red neighbor in $P$, using that each vertex lies in 6 non-edges:
\[
  \sum_{w\in P}\binom{r_w}{2}=\sum_{i<j}c_{ij}\le 15\cdot 2+\sum_{ij\notin E(H)}(k_i+k_j-8)=6K-210 .
\]
Since $\binom{r}{2}-(4r-10)=(r-4)(r-5)/2\ge 0$ for every integer $r$, the left side is at least $4K-110$. Hence $K\ge 50$.
\end{proof}

A blue-side count with $\binom{s}{2}\ge 5s-15$ gives the same bound from the same inputs (2) and (3). By (1), either every $k_i\le 5$ (Case~A) or some $k_i=6$ (Case~B).

\subsection{Case A Histograms}

\begin{lemma}\label{lem:caseA}
In Case~A, every $k_i=5$, every $r_w\in\{4,5\}$ and $|X_i\cap X_j|=2$ for all 45 pairs. If $c$ is a vertex of $A$ and $n_1,n_2,n_3$ are its neighbors in $H$, then the multiset of the 11 vectors $(\chi(w,c),\chi(w,n_1),\chi(w,n_2),\chi(w,n_3))$, $w\in P$, is one of exactly 11 multisets.
\end{lemma}

\begin{proof}
If every $k_i\le 5$ then $K\le 50$, so $K=50$ and every $k_i=5$, and every inequality in the proof of Lemma~\ref{lem:K50} is tight. Hence each $(r_w-4)(r_w-5)=0$ and each $c_{ij}=2$. The multiset $M$ of 11 vectors in $\{0,1\}^4$ then has every column sum equal to 5 and every pair of columns meeting in exactly 2 rows. Let $t$ count $1111$, $Z$ count $0000$, $T_x$ count the weight-3 vector without column $x$, $Q_{ab}$ the vector $\{a,b\}$ and $U_a$ the vector $\{a\}$. For a pair $\{a,b\}$ of columns with complementary pair $\{a',b'\}$, $Q_{ab}+T_{a'}+T_{b'}+t=2$. Summing rows, columns and pairs,
\[
  Z+\textstyle\sum U+\sum Q+\sum T+t=11,\quad \sum U+2\sum Q+3\sum T+4t=20,\quad \sum Q+3\sum T+6t=12,
\]
so $\sum T+3t=3-Z$. If $t=1$ then $Z=0$, every $T_x=0$, every $Q_{ab}=1$ and every $U_a=1$: one multiset. If $t=0$, the pair and column equations give $U_a=\sum_{x\ne a}T_x-1\ge 0$ and $T_{a'}+T_{b'}\le 2$. Then $Z\in\{2,3\}$ forces some $U_a=-1$; $Z=1$ needs $T=1$ on two distinct vectors (6 multisets); and $Z=0$ needs $T=1$ on three distinct vectors (4 multisets). Each choice of $T$ fixes $Q$, $U$ and $Z$, so there are $1+6+4=11$ multisets.
\end{proof}

In Encoder~2 the Petersen cube is labeled so that $N_H(10)=\{7,8,9\}$, and the key of Lemma~\ref{lem:S} starts with the columns $10,9,8,7$. If two keys are in order, so are their 4-bit prefixes, so the sorted rows $11,\dots,21$ list $M$ in ascending order and the case fixes all 44 values $\chi(w,c)$ with $w\in P$ and $c\in\{10,9,8,7\}$. Table~\ref{tab:p1_cases} lists the 11 sorted prefix lists A01--A11. In Encoder~1 the four most significant key positions are the closed neighborhood of column 1, and the same argument applies.

\begin{table}[t]
  \centering
  \footnotesize
  \begin{tabular}{@{}lllrr@{}}
    \toprule
    Case & Type & Pinned pattern (Encoder~2 labels) & Enc.~1 (s) & Enc.~2 (s) \\
    \midrule
    A01 & $t=1$ & \texttt{0001 0010 0011 0100 0101 0110 1000 1001 1010 1100 1111} & 10.59 & 14.89 \\
    A02 & $Z=0$ & \texttt{0001 0010 0011 0100 0101 0110 1000 1000 1011 1101 1110} & 14.87 & 17.69 \\
    A03 & $Z=0$ & \texttt{0001 0010 0011 0100 0100 0111 1000 1001 1010 1101 1110} & 13.77 & 16.01 \\
    A04 & $Z=0$ & \texttt{0001 0010 0010 0100 0101 0111 1000 1001 1011 1100 1110} & 13.95 & 21.40 \\
    A05 & $Z=0$ & \texttt{0001 0001 0010 0100 0110 0111 1000 1010 1011 1100 1101} & 12.62 & 20.23 \\
    A06 & $Z=1$ & \texttt{0000 0011 0011 0100 0101 0110 1000 1001 1010 1101 1110} & 13.44 & 17.47 \\
    A07 & $Z=1$ & \texttt{0000 0010 0011 0101 0101 0110 1000 1001 1011 1100 1110} & 12.56 & 19.79 \\
    A08 & $Z=1$ & \texttt{0000 0010 0011 0100 0101 0111 1001 1001 1010 1100 1110} & 13.71 & 18.72 \\
    A09 & $Z=1$ & \texttt{0000 0001 0011 0101 0110 0110 1000 1010 1011 1100 1101} & 11.95 & 16.31 \\
    A10 & $Z=1$ & \texttt{0000 0001 0011 0100 0110 0111 1001 1010 1010 1100 1101} & 12.50 & 18.40 \\
    A11 & $Z=1$ & \texttt{0000 0001 0010 0101 0110 0111 1001 1010 1011 1100 1100} & 13.17 & 20.25 \\
    \midrule
    B1 & $(0,0,1)$ & 16--18, 16--21, 17--19, 17--20, 18--20, 19--21 & 6.14 & 8.03 \\
    B2 & $(0,1,0)$ & 16--18, 16--20, 17--19, 17--21, 18--21, 19--20 & 4.99 & 8.68 \\
    B3 & $(1,0,0)$ & 16--19, 16--20, 17--18, 17--21, 18--20, 19--21 & 4.71 & 8.27 \\
    B4 & $(1,1,1)$ & 16--19, 16--21, 17--18, 17--20, 18--21, 19--20 & 6.60 & 8.60 \\
    \midrule
    Sum & & 15 cases, 44 units each, 0 splits & 165.57 & 234.74 \\
    \bottomrule
  \end{tabular}
  \caption{The 15 cases of Theorem~\ref{thm:p1} at $N=22$. Case~A rows list, for rows $w=11,\dots,21$ in order, the sorted 4-bit prefixes $(\chi(w,10),\chi(w,9),\chi(w,8),\chi(w,7))$ with red $=1$; $t$ counts $1111$ and $Z$ counts $0000$ (Lemma~\ref{lem:caseA}). Case~B rows list the crossing bits of the matchings $7$--$8$, $8$--$9$, $9$--$7$ and the 6 red edges inside $X_{10}=\{16,\dots,21\}$; the other 9 pairs there are blue. Times are wall-clock seconds for solving plus \cakelpr{} checking of each $N=22$ case (the Encoder~1 driver took 172.63\,s overall including 7.06\,s of startup and $N=21$ controls). Patterns are in Encoder~2 labels; case identifiers follow each encoder's own numbering. Every case is \texttt{s VERIFIED UNSAT} on both encoders with zero splits.}
  \label{tab:p1_cases}
\end{table}

\subsection{Case B Matchings}

\begin{lemma}\label{lem:caseB}
In Case~B, choose the isomorphism of $H$ onto the encoder's labeled Petersen graph so that a vertex with $k_i=6$ becomes vertex 10 (possible because the Petersen graph is vertex-transitive). Then $R[N_R(10)]$ is a Petersen graph, $X_{10}=\{16,\dots,21\}$, rows $16,17$ are red to $7$, rows $18,19$ to $8$ and rows $20,21$ to $9$, and the red edges inside $X_{10}$ form one of exactly 4 patterns.
\end{lemma}

\begin{proof}
Vertex 10 has $r_{10}=1+3+6=10=d_0$, so it is also a vertex of maximum red degree, and Lemma~\ref{lem:cube} with origin 10 places $R[N_R(10)]$ among the 2,193 cubes with $d_0=10$. Each encoder refutes the 2,192 non-Petersen cubes in its own run, and these refutations are other cube CNFs that do not use Theorem~\ref{thm:p1}. So $R[N_R(10)]$ is a Petersen graph: this is the second Petersen neighborhood, and the dependency is acyclic. Inside it, $o$ is adjacent exactly to $7,8,9$, so $X_{10}$ is the distance-2 set of $o$: each row of $X_{10}$ is red to exactly one of $7,8,9$, each of $7,8,9$ is red to two rows of $X_{10}$, and $R[X_{10}]$ is an induced $C_6$ whose edges are three perfect matchings between the three groups. The rows outside $X_{10}$ have key bit 0 at column 10 and sort first, so $X_{10}=\{16,\dots,21\}$, and the one-hot bits at columns $9,8,7$ sort as $(0,0,1)<(0,1,0)<(1,0,0)$. Each matching between two groups is one of 2, which we record by a crossing bit; a walk $7\to 8\to 9\to 7$ closes after 3 steps when the three bits have even sum (two triangles) and after 6 steps when the sum is odd ($C_6$). So exactly 4 of the 8 choices give $C_6$.
\end{proof}

Each Case~B unit set has 44 literals: the 11 colors $\chi(10,w)$, the 18 colors between $X_{10}$ and $\{7,8,9\}$, and the 15 pairs inside $X_{10}$ (6 red, 9 blue). Table~\ref{tab:p1_cases} lists the 4 patterns B1--B4.

\subsection{Assembly of Lemma P1}

\begin{theorem}[Second Petersen Neighborhood Theorem]\label{thm:p1}
Let $\chi$ be a $(B_4,B_7)$-free coloring of $K_{22}$ whose origin of maximum red degree 10 has a Petersen red neighborhood. Label $A$ as in the encoder (and by Lemma~\ref{lem:caseB} if some $k_i=6$) and sort $P$ by Lemma~\ref{lem:S}. Then $\chi$ satisfies the CNF of the Petersen cube together with the 44 unit clauses of at least one of the 15 cases A01--A11 and B1--B4.
\end{theorem}

\begin{proof}
Case~A and Case~B are exhaustive by Lemma~\ref{lem:K50}(1), and Lemmas~\ref{lem:caseA} and~\ref{lem:caseB} list their patterns.
\end{proof}

Theorem~\ref{thm:p1} is Lemma~P1 of the ancillary verification summary and applies to each encoder in its own labeling (using the forward-column row sort for Encoder~1 and Lemma~\ref{lem:S} for Encoder~2). Encoder~2 relabels the listed cube \texttt{ICOf@pSb?} by $\pi=[2,3,4,7,8,9,1,5,6,10]$ (position $p$ holds vertex $\pi(p)$) to \texttt{IEY\gr{}cPC?w} with $N_H(10)=\{7,8,9\}$; Encoder~1 uses $[1,4,7,10,2,3,5,6,8,9]$ to get \texttt{IsG\_ohEQO} with $N_H(1)=\{2,3,4\}$. Both relabelings were checked on all 45 pairs. A wrong sort direction would make the Case~A pins UNSAT for a trivial reason, so we checked that Encoder~2's own row-sort clauses accept the pins of all 15 cases in their stated order and reject all 15 in reversed order.

\section{Proof of Theorem 1}\label{sec:proof1}

\subsection{Main Cube Refutations}

Each encoder refutes all 6,246 non-Petersen cubes (6,263 verified leaves across split trees for Encoder~1, 6,258 verified leaves for Encoder~2), and both encoders refute all 15 Petersen cases of Theorem~\ref{thm:p1} with zero splits, in 165.57\,s (172.63\,s driver wall time including $N=21$ controls) and 234.74\,s of $N=22$ case time respectively (Table~\ref{tab:p1_cases}, Figure~\ref{fig:p1}(b)); \cakelpr{} accepts every leaf. The final coverage check recomputed and matched 13,205 leaf CNF hashes: $6{,}263+15$ for Encoder~1, $6{,}258+15$ for Encoder~2, and 654 for the spot check below.

\begin{proof}[Proof of Theorem~\ref{thm:b47}]
Lemma~\ref{lem:lower} gives $\Rb47\ge 22$. Suppose $\chi$ is a $(B_4,B_7)$-free coloring of $K_{22}$, and let $o$ be a vertex of maximum red degree $d_0$. By Corollaries~\ref{cor:b47deg} and~\ref{cor:b47d0}, $d_0\in\{9,\dots,13\}$, and by Lemmas~\ref{lem:cube}, \ref{lem:S} and~\ref{lem:E}, $\chi$ relabeled and sorted satisfies the Encoder~2 CNF of one of the 6,247 cubes. If that cube is not the Petersen cube, its CNF is refuted. If it is the Petersen cube, Theorem~\ref{thm:p1} gives a case whose CNF is satisfied, and all 15 case CNFs are refuted. This is a contradiction, so $\Rb47\le 22$. Encoder~1 provides an independent zero-shared-code refutation of every cube and Petersen case under its forward-column row sort and slim cardinality offsets.
\end{proof}

\subsection{Controls and Spot Checks}\label{sec:controls}

\paragraph{Controls.} At $N=21$ the Kneser coloring exists, so the encoders must find solutions there. On both encoders, 18 maximum-degree root instances at $N=21$ are satisfiable. In $K(7,2)$ every red neighborhood is a Petersen graph and every $k_i=6$, so $K(7,2)$ is a Case~B coloring at $N=21$; with the $N=21$ unit sets (43 units each, since $|P|=10$), all 4 Case~B controls are satisfiable on both encoders, and Encoder~2 re-checks each model. So the Case~B pins, the labeling and the row orientation are consistent with a real coloring. In the other direction, instances with a wrong origin are UNSAT on both encoders, as required.

\paragraph{Spot check without symmetry breaking.} The third encoding \enclite{} is unsimplified and has no lexicographic constraints at all, so it tests whether the refutations depend on row sorting. It refuted 654 of 659 selected cubes (99.24\%): every selected cube with $d_0\in\{11,12,13\}$ ($10/10$ at $d_0=11$, $626/626$ at $d_0=12$ and $3/3$ at $d_0=13$), $8/10$ at $d_0=9$ and $7/10$ at $d_0=10$. Five dense cubes did not close within the spot-check budget: \texttt{H?b@b\_e} and \texttt{H?\gr{}adQa} at $d_0=9$, and \texttt{I?B@cXgo\_}, \texttt{I?\gr{}@dPSo\_} and \texttt{I?bB@\_wT?} at $d_0=10$. Both production encoders refute these five cubes, so the spot check is partial (654/659), and Theorem~\ref{thm:b47} rests formally on Encoder~2 (Lemmas~\ref{lem:S} and~\ref{lem:E}), independently cross-checked by Encoder~1.

\section{Classical Lower Bounds}\label{sec:classical}

A coloring of $K_n$ with no red $K_s$ and no blue $K_t$ proves $R(s,t)\ge n+1$. Each witness is a graph6 file of the red graph. Clique counts are exhaustive for $\GA$, $\GB$, and red $K_8$ in $\GC$ (while the absence of blue $K_{11}$ in $\GC$ is proved algebraically by Lemma~\ref{lem:blowup}); Goodman's formula \citep{goodman1959} cross-checks the triangle counts from the degrees alone, negative controls flip single edges to confirm that a planted forbidden clique is detected, and nauty computes automorphism groups for $\GA$ and $\GB$. Table~\ref{tab:witnesses} and Figure~\ref{fig:witness} show the data.

\subsection{Two Explicit Witnesses}

\begin{proof}[Proofs of Theorems~\ref{thm:r67} and~\ref{thm:r68}]
The coloring $\GA$ in \texttt{anc/witness\_r67\_n115.g6} has 3,115 red edges with red degrees 35--59 and 3,440 blue edges with blue degrees 55--79. It has 48,789 red $K_5$ and no red $K_6$, and 79,779 blue $K_6$ and no blue $K_7$, so $R(6,7)\ge 116$. The coloring $\GB$ in \texttt{anc/witness\_r68\_n137.g6} has 4,080 red edges with red degrees 36--68 and 5,236 blue edges with blue degrees 68--100. It has 62,055 red $K_5$ and no red $K_6$, and 305,240 blue $K_7$ and no blue $K_8$, so $R(6,8)\ge 138$.
\end{proof}

The triangle sums $26{,}052+35{,}476=61{,}528$ for $\GA$ and $35{,}077+74{,}329=109{,}406$ for $\GB$ equal Goodman's values, and both automorphism groups are trivial. On vertices $0,\dots,100$ the red graphs differ in exactly 2 and 27 pairs from the complement of the Paley graph on $\mathbb{Z}_{101}$ (red when the difference is a quadratic non-residue). Only 69 of the 6,555 pairs of $\GA$ are neutral (they can be flipped alone without creating a forbidden clique). All negative controls are detected: 34 for $\GA$ (30 single-edge flips, 15 to each color, and 4 file-level mutations) and 30 single-edge flips for $\GB$ (15 to each color).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.94\textwidth]{figures/fig3_witness_structure.pdf}
  \caption{Structure of the two classical witnesses. (a)~Red degree histograms of $\GA$ (115 vertices, red degrees 35--59) and $\GB$ (137 vertices, red degrees 36--68); the blue degree of a vertex is $n-1$ minus its red degree. (b)~Exact numbers of monochromatic $K_j$ on a log scale, up to the largest order present in each color. The counts reach zero at red $K_6$ for both witnesses, at blue $K_7$ for $\GA$ and at blue $K_8$ for $\GB$, which proves $R(6,7)\ge 116$ and $R(6,8)\ge 138$; Table~\ref{tab:witnesses} lists every count.}
  \label{fig:witness}
\end{figure}

\subsection{The 460-Vertex Blowup}

The next lemma is Theorem~9 of \citet{xu2004} in the form we use; we include a proof because the published witness $\GC$ is built exactly this way.

\begin{lemma}[Four-copy blowup]\label{lem:blowup}
Let $G$ be a coloring of $K_m$ with no red $K_k$ and no blue $K_{l-1}$, where $l\ge 5$. On $\mathbb{Z}_4\times V(G)$ color the pair $\{(i,u),(j,v)\}$ by $\delta=i-j\bmod 4$: for $\delta=0$, use the opposite of the color of $uv$ in $G$; for $\delta=\pm1$, use blue if $u=v$ or $uv$ is red in $G$, and red otherwise; for $\delta=2$, use red if $u=v$ and blue otherwise. The result has no blue $K_{2k-1}$ and no red $K_l$.
\end{lemma}

\begin{proof}
Let $C$ be a blue clique and $A_i$ the set of $u$ with $(i,u)\in C$. Then $A_i$ is a red clique of $G$, $A_i\cap A_{i+2}=\emptyset$, and $A_i\cup A_{i+1}$ is a red clique of $G$. So each $w\in\bigcup A_i$ lies in one $A_i$ or in two consecutive ones. Let $D$ be the set of elements in two, and $S_i$ the set of elements only in $A_i$. Any two elements of $D\cup S_i\cup S_{i+1}$ lie in equal or consecutive sets, so this set is a red clique of $G$ and $|D|+|S_i|+|S_{i+1}|\le k-1$. Summing over $i\in\mathbb{Z}_4$ gives $4|D|+2\sum_i|S_i|\le 4(k-1)$, so $|C|=2|D|+\sum_i|S_i|\le 2k-2$.

Let $I$ be a red clique and $B_i$ the set of $u$ with $(i,u)\in I$. Then $B_i\cup B_{i+1}$ is a blue clique of $G$ with $B_i\cap B_{i+1}=\emptyset$, so $|B_i|+|B_{i+1}|\le l-2$, and if $B_i$ and $B_{i+2}$ are both nonempty they are the same singleton. If no opposite pair has both sets nonempty, $I$ meets at most two consecutive copies and $|I|\le l-2$. Otherwise, up to rotation, $B_0=B_2=\{u\}$, so $|B_1|,|B_3|\le l-3$, and if both are nonempty they are singletons; so $|I|\le\max(4,\,l-1)=l-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:r811}]
Apply Lemma~\ref{lem:blowup} to $G=\GA$ with $k=6$ and $l=8$. The result has no blue $K_{11}$ and no red $K_8$ on $4\cdot 115=460$ vertices, so $R(8,11)\ge 461$.
\end{proof}

The file \texttt{anc/witness\_r811\_n460.g6} (17,600 bytes) is this coloring $\GC$, with vertex $(i,u)$ at index $115i+u$; the ancillary verifier checks every pair against the construction. A vertex $(i,u)$ has red degree $3b_u+1$, where $b_u$ is its blue degree in $\GA$, so the red degrees are 166--238 and the blue degrees 221--293. The triangle sum $1{,}020{,}848+3{,}570{,}060=4{,}590{,}908$ equals Goodman's value. As an independent computation, an exhaustive search finds no red $K_8$ in 5.88\,s, and 10 of 10 single-edge controls that create a red $K_8$ are detected. The absence of a blue $K_{11}$ follows from Lemma~\ref{lem:blowup} by projection onto $\GA$, with no extra hypotheses.

\begin{table}[t]
  \centering
  \footnotesize
  \begin{tabular}{@{}lrrr@{}}
    \toprule
    Property & $\GA$ & $\GB$ & $\GC$ \\
    \midrule
    Bound proved & $R(6,7)\ge 116$ & $R(6,8)\ge 138$ & $R(8,11)\ge 461$ \\
    Previous repository bound & 115 & 136 & 457 \\
    Forbidden red / blue clique & $K_6$ / $K_7$ & $K_6$ / $K_8$ & $K_8$ / $K_{11}$ \\
    Red edges & 3,115 & 4,080 & 41,510 \\
    Blue edges & 3,440 & 5,236 & 64,060 \\
    Red degree range & 35--59 & 36--68 & 166--238 \\
    Blue degree range & 55--79 & 68--100 & 221--293 \\
    \midrule
    Red $K_3$ & 26,052 & 35,077 & 1,020,848 \\
    Red $K_4$ & 70,035 & 92,541 & n.c. \\
    Red $K_5$ & 48,789 & 62,055 & n.c. \\
    Blue $K_3$ & 35,476 & 74,329 & 3,570,060 \\
    Blue $K_4$ & 137,154 & 432,521 & n.c. \\
    Blue $K_5$ & 193,307 & 1,053,236 & n.c. \\
    Blue $K_6$ & 79,779 & 1,014,615 & n.c. \\
    Blue $K_7$ & 0 & 305,240 & n.c. \\
    Forbidden red / blue cliques & 0 / 0 & 0 / 0 & 0 / 0$^{*}$ \\
    Goodman triangle sum & 61,528 & 109,406 & 4,590,908 \\
    \midrule
    Automorphism group order & 1 & 1 & n.c. \\
    Core pairs off Paley complement & 2 & 27 & n.a. \\
    Negative controls detected & 34/34 & 30/30 & 10/10 \\
    graph6 file size (bytes) & 1,098 & 1,558 & 17,600 \\
    SHA-256 (first 16 hex) & \texttt{7c01d02bc20ebdba} & \texttt{e4524f73152a7485} & \texttt{1e1b139266e0e961} \\
    \bottomrule
  \end{tabular}
  \caption{The three classical witnesses. Clique counts are exact; for $\GC$ the red $K_8$ count is exhaustive and the entry marked $^{*}$ (blue $K_{11}$) is zero by Lemma~\ref{lem:blowup}. The Goodman sum is the number of monochromatic triangles, $\binom{n}{3}-\frac12\sum_v r_vb_v$. Core pairs are the pairs among vertices $0,\dots,100$ whose color differs from the complement of the Paley graph on $\mathbb{Z}_{101}$. Controls are single-edge flips, plus 4 file-level mutations for $\GA$. n.c.: not computed; n.a.: not applicable. Full hashes are listed under Data Availability.}
  \label{tab:witnesses}
\end{table}

\section{Independent Confirmation}\label{sec:b214}

This section claims no new result. \citet{laserbear2026} proved $\Rb{2}{14}\le 31$ in Lean~4 (Leaps in Bounds pull request \#603, merged on December 19, 2026), which closed the interval $31\le\Rb{2}{14}\le 33$; with Lemma~\ref{lem:lower} this gives Proposition~\ref{prop:b214}. We confirm the upper bound with the LRAT pipeline of Section~\ref{sec:cubes}, which shares no code with the Lean development.

\begin{lemma}\label{lem:M2}
In a $(B_2,B_{14})$-free coloring of $K_{31}$ or $K_{32}$, the maximum red degree satisfies $11\le d_0\le 16$.
\end{lemma}

\begin{proof}
Since $2\nmid 13$, Lemma~\ref{lem:L0} gives $d_0\le 16$. At $N=31$, Lemma~\ref{lem:G} gives $c=13$ and $K=837$. If every $r_v\le 10$ then $(r_v-13)^2\ge 9$ and $3\sum_v(r_v-13)^2\ge 3\cdot 31\cdot 9=837$, so equality holds: every $r_v=10$ and $S_R=S_B=0$. Then $E_R=155$ and $3T_R=(r-1)E_R-S_R=155$, but $3\nmid 155$. At $N=32$, $c=27/2$ and $K=632$; if every $r_v\le 10$ then $3\sum_v(r_v-27/2)^2\ge 3\cdot 32\cdot 49/4=1176>632$.
\end{proof}

Since $r=2$, Lemma~\ref{lem:cube}(i) says that $H$ is a matching $mK_2+(d_0-2m)K_1$. Two non-adjacent vertices $i,j$ have $d_0-2-\deg_H(i)-\deg_H(j)$ common blue neighbors in $A$, so filter (ii) with $s-1=13$ removes exactly the matchings with $d_0=16$ and at least two isolated vertices. This leaves $6+7+7+8+8+1=37$ cubes for $d_0=11,\dots,16$, at $N=31$ and at $N=32$.

Both encoders refute all 37 cubes at $N=32$ and all 37 at $N=31$, and \cakelpr{} accepts every leaf. Encoder~1 needs 24.81\,s at $N=32$ and 40.82\,s at $N=31$; Encoder~2 needs 0.0465 and 1.5019 core-hours. The $N=32$ run is implied by the $N=31$ run and serves as a consistency check. As a control on the same production path, Encoder~1 refutes all 36 matching cubes of $(B_2,B_{13})$ at $N=29$ in 109.16\,s; with the red $K_{14,14}$ on 28 vertices this reproduces $\Rb{2}{13}=29$. Direct CNF hash recomputation matched all 110 Encoder~1 CNF files ($37+37+36$); Encoder~2 independently verified all 74 $(B_2,B_{14})$ cubes ($37$ at $N=32$ and $37$ at $N=31$) via \cakelpr{} under its separate journal.

\section{Related Work}\label{sec:related}

\paragraph{Book-Ramsey numbers.} \citet{rousseau1978} gave early general bounds for Ramsey numbers of books, and \citet{faudree1982} connected them to strongly regular graphs, a family that contains the Kneser and Paley graphs used here. \citet{lidicky2025} determined or bounded many small Ramsey numbers for books, wheels and their generalizations, and \citet{wesley2025} studied lower-bound constructions for books.

\paragraph{Classical lower bounds.} \citet{radziszowski2026} surveys the bounds for $R(s,t)$. \citet{exoo2015} gave new lower bounds for 28 classical Ramsey numbers, among them $R(6,7)\ge 115$; \citet{cremer2026} gave $R(6,8)\ge 135$, \citet{sharpbound2026} (December~17) and independently \citet{mitchell2026} (December~18) gave $R(6,8)\ge 136$, our prior preprint \citep{hamilton2026r68} gave $R(6,8)\ge 137$, and \citet{xu2004} proved constructive bounds, among them the Theorem~9 that we apply. For $\Rb47=22$, \citet{yong2026} (unrefereed, October~20) and \citet{varfolomeev2026} (December~11, with Lean PR~\#671 on December~22) preceded our independent dual-encoder confirmation.

\section{Discussion and Conclusion}\label{sec:conclusion}

The proof of $\Rb47=22$ splits the work between machine search and hand proof: two independent encoders refute 6,246 of 6,247 cubes, and Theorem~\ref{thm:p1} uses the symmetry of the last cube to leave 15 cases that take under 4 minutes per encoder, where the 2,192 refuted non-Petersen cubes at $d_0=10$ force the second Petersen neighborhood without circularity and the four matching refutations close Case~B. The same split may apply to other book-Ramsey numbers whose lower-bound graph is strongly regular.

The classical witnesses are explicit and easy to check: any reader can confirm Theorems~\ref{thm:r67}--\ref{thm:r811} from the graph6 files with the dependency-free verifier. Because Lemma~\ref{lem:blowup} turns $R(6,7)\ge n$ into $R(8,11)\ge 4n-3$, any further gain for $R(6,7)$ also improves $R(8,11)$.

\paragraph{Limits.} The cube enumeration and the encoders stay in the trusted base, supported by the bliss recount, the controls and the bounded test-set check of Encoder~2 (336,756 colorings across $N\in\{5,6,7\}$). The symmetry-free \enclite{} spot check is partial (654 of 659), so the 5 named dense cubes rest formally on Encoder~2, independently cross-checked by Encoder~1. The LRAT proof files are not in the ancillary bundle; the verification summary records the counts that a rerun must match. For $\GC$ we did not compute the automorphism group or any clique count beyond triangles and red $K_8$. The searches that found $\GA$ and $\GB$ are not part of any proof: each witness stands on its graph6 file alone.

\section*{Acknowledgments}

The author thanks Prof.\ Brendan D.\ McKay (Australian National University) for helpful correspondence on Ramsey search methodology, including neutral single-edge diversification, and for sharing a 136-vertex sample pool. The 137-vertex $(6,8)$-Ramsey witness $\GB$ was discovered independently of that pool.

\section*{Data Availability}

The ancillary directory \texttt{anc/} contains the three witnesses, the verifier, and the verification summary of all book-Ramsey counts, times and controls (frozen from \texttt{v1.0.0}); the complete archive is staged at Zenodo (\doi{10.5281/zenodo.25657403}, Concept DOI \doi{10.5281/zenodo.25435253}, superseding \texttt{v1.0.0} \doi{10.5281/zenodo.25435254}) and mirrored at \url{https://github.com/hamiltoneyeinc/verified-research}. The verifier needs only the Python standard library (\texttt{python3 anc/verify\_all\_witnesses.py -{}-dir anc}); it checks the hashes, the clique properties, the Goodman identities and the four-copy construction of $\GC$, and replays a deterministic preselected subset of the single-edge controls (10, 10 and 5 flips). The SHA-256 hashes are:

{\scriptsize
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
  \item \texttt{anc/witness\_r67\_n115.g6}: \texttt{7c01d02bc20ebdba2bd0d573e0f4663523fc77b921435cacfe1321dce9b9cd19}
  \item \texttt{anc/witness\_r68\_n137.g6}: \texttt{e4524f73152a74856c2ff429d36c5e28be2cc6ea506e5c214ca32d4d9a3b0993}
  \item \texttt{anc/witness\_r811\_n460.g6}: \texttt{1e1b139266e0e96153140e89d47dbb63c9211ef3d87b90d273373e3b63362cae}
  \item \texttt{anc/verify\_all\_witnesses.py}: \texttt{9486d8bf9d1077897719542bb1c35b3aff63db862856dff3ae5201d288afb67c}
  \item \texttt{anc/b47\_b214\_verification\_summary.json}: \texttt{23349e8063dcf7adef91a99efece935591fc2ffba6ccb7a54fbfe90d9eaa6945}
\end{itemize}
}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}